\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Undecidability of regularity in binary rewrite games},
 pdfauthor={Christopher D. Long},pdfsubject={MSC 2020 91A46, 03D25, 68Q45},pdfkeywords={Rewrite games, regular languages, undecidability, Sprague-Grundy values, unary conjunctive grammars}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb N}
\newcommand{\Pos}{\mathbb N_{>0}}
\newcommand{\ce}{\Sigma^0_1}
\newcommand{\reg}{\mathsf{Reg}}
\newcommand{\Pre}{\operatorname{Pre}}
\newcommand{\Lft}{\mathcal L}
\newcommand{\Rgt}{\mathcal R}
\newcommand{\Pow}{\mathcal P}
\newcommand{\Valid}{\mathcal C}
\newcommand{\adv}{\operatorname{adv}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{Undecidability of regularity\\[2pt] in binary rewrite games}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{14 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We prove Conjecture 35 of Duch\^ene, Marsault, Parreau and Rigo. Given a finite set of strictly length-decreasing substring rules, deciding whether the normal-play winning positions form a regular language is $\ce$-complete. Over a binary alphabet only the length of one left-hand side $a^k$ needs to vary. Every word in the resulting family of games has Grundy value at most $31$. In this family the winning and losing languages are either both regular or both outside the context-free languages. Four arithmetic progressions of run lengths implement a set equation. We control the two ends of a word separately, so the reduction applies to the full language of positions without a promise on the input word.
\end{abstract}
\section{Introduction}
A finite rewrite game on an alphabet $A$ is given by a finite set $R$ of pairs of words. A move replaces any occurrence of $u$ by $v$ for a rule $u\to v$ in $R$. Thus $xuy\to xvy$ for arbitrary words $x,y$, including the empty word. The two players have the same moves. A player unable to move loses. We require $|u|>|v|$ in every rule. Write $W_R\subseteq A^*$ for the words from which the player to move can win and $P_R=A^*\setminus W_R$.

Duch\^ene, Marsault, Parreau and Rigo \cite[Definition~22]{D} call these games strongly terminating. Their Theorem~24 shows that it is undecidable whether $W_R$ meets a given star-free regular language. Problem~34 asks whether $W_R$ itself is regular, and Conjecture~35 asserts that this decision problem is undecidable. A simulation on a prescribed set of starting words can leave all other words uncontrolled. This is the obstacle to using such a simulation in the regularity problem.

\begin{theorem}\label{main}
Let $\reg$ be the set of finite strictly length-decreasing systems on $\{a,b\}$ with regular winning language. Then $\reg$ is $\ce$-complete under computable many-one reductions. There are a fixed finite system $R_*$ and positive integers $\alpha,\beta,B$, with $B>1$, such that for $e\in\N=\{0,1,\ldots\}$ the systems
\[
 R_e=R_*\ \cup\ \{a^{\alpha+\beta B^e}\longrightarrow a^{64}baba^{64}\}
\]
have the following properties.
\begin{enumerate}
\item The set $\{e:R_e\in\reg\}$ is $\ce$-complete.
\item Every word has Grundy value at most $31$, and this bound is attained.
\item Either $P_{R_e},W_{R_e}$ are both regular, or neither is context-free. In the second case the outcomes on $ba^{386}ba^n b$ are not eventually periodic in $n$.
\end{enumerate}
\end{theorem}

A set is $\ce$-complete if it is computably enumerable and every computably enumerable set reduces to it. Rule words may be written out in full. Their lengths need only be computable. Every strictly length-decreasing unary system has regular winning language. The empty system is trivial. Otherwise, beyond the longest left-hand side, the outcome at length $n$ depends on a fixed finite window of previous outcomes, so a repeated window forces a periodic tail.

\subsection{Method and earlier work}
Waldmann \cite{W} related rewrite games to periodicity in taking-and-breaking games. The use of one more heap to distinguish Grundy values is central to that correspondence \cite[Theorems~3 and~18]{D}. Liang \cite[Sections~3.2 and~3.4]{Li} studies automata on lists of heaps with endpoint delimiters. Such lists motivate our interior runs. Even if all those lists have regular outcomes, one must still analyze runs that lack one or both delimiters.

Eggimann and Grigoruk \cite[Lemmas~4.1 and~5.1]{EG} used two tests on a sumset to construct a bounded aperiodic octal game. Their key device makes one move fill a gap in the option values left by the other test. Gu \cite{Gu} reports a different construction with unbounded values. The companion manuscript \cite[Sections~3--5]{Long} encodes an undecidable problem in the two tests. We give the needed encoding in Section~\ref{computation}, retaining an ordinary power sequence as the witness to nonperiodicity. The encoding builds on work on unary grammars and equations over sets of integers \cite{J,JOa,JO,OR}.

Our main construction, in Sections~\ref{rules}--\ref{ends}, implements the tests directly by rewriting. A rule can put a short, fixed run between its two surviving parts. Its Grundy value adjusts their exclusive or. This permits modulus $16$ and leaves a small residue calculation that can be checked by hand. The reduction uses rules outside the taking-and-merging subclass of \cite{D}.

\subsection{The upper bound}\label{sec:upper}
For a regular language $L$, the set $\Pre_R(L)$ of words with a move into $L$ is effectively regular. Take a deterministic finite automaton for $L$. For each rule $u\to v$ and state $q$, concatenate the language of prefixes reaching $q$, the singleton $\{u\}$, and the language accepted starting at $\delta(q,v)$. Take the union over rules and states. A proposed automaton for $P_R$ passes the test precisely when
\[
                         L=A^*\setminus\Pre_R(L).
\]
Induction on length gives a unique solution, namely $P_R$. Enumerating automata proves the upper bound on any finite alphabet. This is the one-step outcome test used more generally in \cite{D,Li}.

\section{A binary system for two sumset tests}\label{rules}
For sets of integers write $X+Y=\{x+y:x\in X,\ y\in Y\}$. Let $E\subseteq\N$ and $I,J\subseteq\Pos$ be finite. Define
\begin{equation}\label{set}
 \Lft=E\cup(Z+Z+I),\qquad \Rgt=E\cup(Z+Z+J),\qquad Z=\Lft\cap\Rgt .
\end{equation}
Since every shift in $I,J$ is positive, these sets are determined uniquely in increasing order of membership index.

The Grundy value of a word is the least nonnegative integer absent from its option values (the mex). It is zero exactly on losing words. Independent components combine by bitwise exclusive or, written $\oplus$, by the Sprague--Grundy theorem \cite[Sections~1--2]{Sie}. For $t\in\N$ put
\[
 F_t=64+320t,\qquad X_t=66+320t,\qquad C_t=118+320t,\qquad D_t=165+320t.
\]
The aim is to give the run of length $X_t$ value $17$ precisely for $t\in Z$. The right test raises its value to at least $16$. The left test then supplies an option of value $16$ via the nearby length $F_t$. Two copies of the result at $C_t,D_t$ allow a later split to use the same set twice. In the table a check mark means that the reversal of the displayed rule is included as well. All rows describe ordinary substring replacements.
\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
 & Rule & Reverse & Range\\
\midrule
1 & $ba^k b\to bb$ & & $1\le k\le31$\\
2 & $ba^{k+1}\to ba$ & $\checkmark$ & $1\le k\le31,\ k\ne16$\\
3 & $ba^{F_t} b\to bb,\quad ba^{X_t} b\to ba^2 b$ & & $t\in E$\\
4 & $ba^{116}\to ba^{16}ba^7ba^{64}$ & $\checkmark$ & \\
5 & $ba^{111}\to ba^{16}ba^5ba^{64}$ & $\checkmark$ & \\
6 & $a^{320s+8}\to a^{64}baba^{64}$ & & $s\in I$\\
7 & $a^{320s-89}\to a^{64}ba^2ba^{64}$ & & $s\in J$\\
\bottomrule
\end{tabular}
\end{center}
The first three rows shorten the word. Rows 4 and 5 remove $27$ and $24$ letters respectively. The last two rows have left sides of length at least $328$ and $231$, with right sides of length $131$ and $132$.

\para{Decomposition}
Every existing $b$ remains a delimiter. In a word containing $b$, each move concerns a single run of $a$'s. A rule touching a bounding $b$ retains that $b$ in its position relative to the neighboring run. Even when the two runs share a delimiter, the moves on one run leave the other run and its available boundaries unchanged. The descendants of a run may consist of several new runs. Their outer boundaries are the original ones. Thus the word is a disjunctive sum, with empty runs contributing zero. Let $g(n)$ be the value of an interior run of length $n$, equivalently of $ba^nb$.

\begin{proposition}\label{profile}
Write $r(n)=n\bmod16$. The value $g(n)$ equals $r(n)$ except at the following sites:
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
Type & Length & Value & Condition\\
\midrule
 & $16$ & $16$ & always\\
$F$ & $F_t$ & $16$ & $t\in\Lft$\\
$N$ & $X_t$ & $16$ & $t\in\Rgt\setminus\Lft$\\
$X$ & $X_t$ & $17$ & $t\in Z$\\
$C$ & $C_t$ & $16$ & $t\in Z$\\
$D$ & $D_t$ & $16$ & $t\in Z$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
We induct on length. Call values below $16$ low and the others high. For $1\le n\le16$ rows 1 and 2 supply exactly $0,\ldots,n-1$. For $17\le n\le31$ the whole-run move gives zero, and each positive value below $n-16$ occurs by shortening to that length. The length $n-16$ is forbidden by row 2 and no other child gives the missing value. Also $g(0)=0$.

For $n\ge32$ write $r=r(n)$. For each low $c\ne r$ take $\delta=(r-c)\bmod16$.
Row 2 reaches lengths $n-\delta$ and $n-\delta-16$, both positive. The listed high sites of any given residue are more than $16$ apart, so at least one target gives $c$. Row 2 cannot give $r$. Call an option of value $r$ a hit. Without a hit the value is $r$.

\para{The two copy rules}
Rows 4 and 5 give
\[
                 23\oplus g(n-52),\qquad 21\oplus g(n-47)
\]
when the respective residual lengths are at least $64$. Indeed the two inserted runs contribute $16\oplus7$ and $16\oplus5$. A hit needs a high child. The candidate pairs (length residue, value) at lengths at least $64$ are
\[
                   (0,16),\ (2,16),\ (2,17),\ (6,16),\ (5,16)
\]
in order $F,N,X,C,D$. For row 4 compare the residue plus $4$ modulo $16$ with the value XOR $23$. Only $X$ matches. For row 5 add $15$ and use XOR $21$. Only $C$ matches. Thus these hits give $C_t$ from $X_t$ of value $17$, then $D_t$ from $C_t$ of value $16$.

\para{The two split rules}
The options of rows 6 and 7 are exactly
\begin{equation}\label{split}
 g(i)\oplus g(j)\oplus h,\qquad i,j\ge64,\quad i+j+k=n,
 \quad (k,h)=(320s-120,1)\ \text{or}\ (320s-217,2).
\end{equation}
The untouched portions at the two ends of the occurrence have lengths $i-64$ and $j-64$. Two low children give the wrong parity since $k$ and $h$ have opposite parity. One high child and one low child give a high option. For two high children of types $p,q$, write $(r_p,v_p)$ for their listed data. A hit means
\[
            (r_p+r_q+k)\bmod16=v_p\oplus v_q\oplus h.
\]
For ease of checking, the following are the upper triangles of the XOR of the two sides. A zero marks equality.
\[
\begin{array}{c|rrrrr@{\qquad}c|rrrrr}
6&F&N&X&C&D&7&F&N&X&C&D\\ \hline
F&9&11&10&15&12&F&5&11&10&15&14\\
N&&13&12&1&14&N&&9&8&13&12\\
X&&&13&0&15&X&&&9&12&13\\
C&&&&5&2&C&&&&1&0\\
D&&&&&3&D&&&&&3
\end{array}
\]
The only unordered pairs are $X,C$ for row 6 and $C,D$ for row 7. The identities
\[
 X_u+C_v+320s-120=F_{u+v+s},\qquad
 C_u+D_v+320s-217=X_{u+v+s}
\]
give the exact lengths, in both directions. Row 3 supplies hits at $F_t,X_t$ for each seed. Together the hits at $F_t$ and $X_t$ therefore test $\Lft$ and $\Rgt$, respectively.

\para{The high mex}
It remains to exclude accidental options of value $16$ at all hits and $17$ at the main site $X_t$, apart from the intended move. For a parent residue $r\in\{0,2,6,5\}$ the table gives possible high options minus $16$ from rows 4--7, allowing extra possibilities by using only residues. In the last two columns sets disregard multiplicity.
\[
\begin{array}{c|cc|cc}
 r & 4 &5 &6&7\\ \hline
 0 &11&4&\{2,3,6,7,9\}&\{1,4,5,6,11\}\\
 2 &9&6&\{4,5,8,9,11\}&\{4,7,9,10,11\}\\
 6 &5&2&\{8,9,12,13,15\}&\{8,11,13,14,15\}\\
 5 &6&3&\{6,9,10,11,12\}&\{10,11,12,14,15\}
\end{array}
\]
For a copy of distance $d$ and inserted value $16+w$ the entry is
$((r-d)\bmod16)\oplus w$. For a split take the five values
$((r-k-r_p)\bmod16)\oplus(v_p-16)\oplus h$.
Thus these rules supply neither a zero entry nor a one in the row for residue $2$.

At a high site, the only high-to-high shortening by row 2 is $X_t$ to $F_t$ at distance two. All other distinct candidate lengths are more than $31$ apart, even allowing for length $16$. Row 3 contributes only low options. At a hit the mex is therefore $16$, except at $X_t$ when $F_t$ is high, in which case it is $17$. This is precisely the asserted table. All tests used only strictly shorter runs.
\end{proof}

\section{Outcomes on all words}\label{ends}

\begin{lemma}\label{boundary}
A run of length $n\ge1$ with just one delimiter has value
$f(n)=(n-1)\bmod16$. The values of the bare words $a^n$ are at most $16$ and eventually periodic with period $16$.
\end{lemma}
\begin{proof}
The set of rules is invariant under reversal. For a run with one delimiter use induction on $n$. Rows 1 and 3 require both delimiters. Row 2 reaches every smaller value by removing $1,\ldots,f(n)$ and cannot reproduce $f(n)$. In rows 4 and 5 the two inserted interior runs contribute $23$ or $21$, and the shorter end contributes less than $16$. This is a high option. A split in \eqref{split} now gives $f(i)\oplus g(j)\oplus h$ with $i$ the end length. If $g(j)$ is high then so is the option. Otherwise $g(j)=r(j)$ because $j\ge64$. The parity of $(i-1)+j+h$ differs from that of $n-1$ since $h$ and $k$ have opposite parity. This proves the end formula.

In a bare word only rows 6 and 7 can act. Their options are $f(i)\oplus f(j)\oplus h$, all below $16$. For each fixed $k$ and $n\ge k+143$, the interval $64\le i\le n-k-64$ contains a full set of residues modulo $16$. The set of option values for this rule then depends only on $n\bmod16$. Take the maximum of the finitely many thresholds. With no split rules every bare word is terminal.
\end{proof}

\begin{proposition}\label{link}
All word values are at most $31$. Assume $1\in E$. Then regularity of the winning language is equivalent to eventual periodicity of $Z$. If $Z$ is not eventually periodic, neither outcome language is context-free.
\end{proposition}
\begin{proof}
Each component has value below $32$ by Proposition~\ref{profile} and Lemma~\ref{boundary}. Exclusive or preserves that bound. The word $ba^{16}ba^{15}b$ has value $16\oplus15=31$.

If $Z$ is eventually periodic then so are $\Lft,\Rgt$. Indeed an eventually periodic subset of $\N$ is a finite union of singletons and infinite arithmetic progressions with one common difference. Adding two such sets preserves this form. The table gives eventual periodicity of $g$. A finite automaton can track the current run length up to a threshold and thereafter modulo a common period for the three kinds of run. On reading the first $b$ it records the left end value, and on later $b$'s it adds the completed interior value by XOR. At end of input it uses the right end value, or the bare value if no $b$ occurred. Empty runs have value zero. This computes the whole Grundy function.

Conversely $1\in E$ gives $g(386)=17$, and $17$ occurs only at $X_t$ for $t\in Z$. Hence
\begin{equation}\label{slice}
 \{n\in\N:ba^{386}ba^n b\in P_R\}=\{66+320t:t\in Z\}.
\end{equation}
If either outcome language is context-free, quotienting on the left and right by the fixed words and intersecting with $a^*$ gives a unary context-free language. These closures follow, for instance, by simulating the fixed prefix and suffix in a pushdown automaton. Every unary context-free language is regular by Parikh's theorem \cite{Par}, since a semilinear subset of $\N$ is eventually periodic. Thus the displayed length set or its complement is eventually periodic. If $p$ is a period beyond a threshold, a change of $p$ in $t$ changes $66+320t$ by $320p$. Hence $Z$ is eventually periodic.
\end{proof}

\section{Encoding a computation in one shift}\label{computation}

For completeness we give the part of the reduction from \cite{Long} that precedes the game construction. This avoids invoking any octal periodicity or finite verification result. Compared with \cite{Long}, which also treats automaticity in arbitrary bases, we can use the powers already present in the simulation to prevent periodicity.

\begin{lemma}\label{hard}
There are fixed finite $E\subseteq\N$ with $1\in E$, fixed finite $I_0,J\subseteq\Pos$ and positive integers $\sigma,d,B$, $B>1$, such that for
\[
                         I=I_0\cup\{\sigma+d B^e\}
\]
the set of $e$ for which the solution $Z$ of \eqref{set} is eventually periodic is $\ce$-complete. The added shift exceeds every element of $I_0$.
\end{lemma}

\subsection{Positive sets and counters}
Fix a deterministic register machine on $r\ge1$ nonnegative registers with initial contents $(e,0,\ldots,0)$ and $\ce$-complete acceptance set $K$. We use increment and jump, and a zero test that decrements on the nonzero branch. The usual universal computation suffices \cite{Tur,Min}. A universal simulator accepts the code of a program and its input exactly on halting. Each semidecision problem reduces to this by fixing its program. To implement the simulator, two stacks store the tape on either side of the scanned cell. Each stack uses a base-$b$ integer with nonzero symbol digits, top digit least significant. Unit transfers using scratch registers implement multiplication by $b$ and division with remainder, hence push and pop. Empty stacks supply blanks. The input counter can first be transferred to unary tape. Only a fixed finite number of registers is needed.

Use finite systems of sets of positive integers with binary union, intersection and sum, and constants $\varnothing,\{1\}$. Form all other positive singletons by sums. Set $h=2r+1$, $B=4^h$. For $c>0$ we need
$\Pow(c)=\{cB^j:j\ge0\}$. Start with the scaled equations of Je\.z \cite{J,JO}:
\[
\begin{aligned}
 Y_1&=\{c\}\cup((Y_2+Y_2)\cap(Y_1+Y_3)),\\
 Y_2&=\{2c\}\cup((Y_1+Y_1)\cap(Y_2+Y_6)),\\
 Y_3&=\{3c\}\cup((Y_1+Y_2)\cap(Y_6+Y_6)),\\
 Y_6&=(Y_1+Y_2)\cap(Y_3+Y_3).
\end{aligned}
\]
The solution is $Y_t=\{ct4^j:j\ge0\}$. To check it, divide by $c$. In each of the first two intersections, unequal exponents in the first sum give binary weight two, unequal exponents in the second give weight three, and equal exponents give weight one on both sides. The common terms are $4\cdot4^j$ and $8\cdot4^j$, respectively. In the last two intersections the first sum has one bit in an even and one in an odd position. The second sum has four bits for distinct exponents and two adjacent bits for equal exponents, giving common terms $12\cdot4^j$ and $6\cdot4^j$. Positivity gives uniqueness by increasing length. Intersect $Y_1$ with $A=\{c\}\cup(A+\{c(B-1)\})$. This gives $\Pow(c)$ because $4^j\equiv1\bmod(4^h-1)$ exactly for $h\mid j$, by reducing $j$ modulo $h$.

Encode a vector of nonnegative exponents $(u_0,\ldots,u_{2r})$ by $\sum_{\ell=0}^{2r}4^\ell B^{u_\ell}$. In base four its markers occupy distinct positions $hu_\ell+\ell$. The valid codes form
\[
 \Valid=\sum_{\ell=0}^{2r}\Pow(4^\ell),\qquad
 \adv_\ell(Y)=\big(Y+\Pow((B-1)4^\ell)\big)\cap\Valid\quad (Y\subseteq\Valid).
\]
The latter operation increments just $u_\ell$. Indeed for a valid source $n$ and target $n'$ the equality
\[
                n+4^\ell B^{j+1}=n'+4^\ell B^j
\]
has digits at most two on both sides in base four. At position $hj+\ell$ it forces the source marker to be present. Comparing all remaining digits proves the claim, and the intended increment clearly works.

For register $i$ use the difference $u_a-u_b$ with $a=2i-1,b=2i$. Equality of these exponents is enforced by replacing the two summands of $\Valid$ with $\Pow(4^a+4^b)$. Call the resulting set $D_{ab}$. Strict inequality $u_a>u_b$ is given by
$G_{ab}=\adv_a(D_{ab}\cup G_{ab})$, since repeated increments from equality give exactly the positive differences.

Give each state $q$ a set $M_q$ of codes. It is the union of its incoming terms, with the initial state also receiving
\[
                 \Pow(5)+\left\{\sum_{\ell=2}^{2r}4^\ell\right\}.
\]
This initializes $u_0=u_1=e$ for all $e$ at once and the other exponents to zero. Coordinate zero stays fixed. For an instruction at $q$ on register $i$, the terms sent to the appropriate successor states are
\[
\begin{array}{ll}
\text{increment}&\adv_a(M_q),\\
\text{zero branch}&\adv_b(\adv_a(M_q\cap D_{ab})),\\
\text{positive branch}&\adv_b(M_q\cap G_{ab}).
\end{array}
\]
Advancing both coordinates on a zero branch preserves the difference. Every transition strictly increases the code. Induction on its size recovers exactly the finite computations and keeps all register differences nonnegative. Writing $V$ for the accepting set of codes and $W=\sum_{\ell=1}^{2r}\Pow(4^\ell)$, we obtain
\begin{equation}\label{decision}
              V\cap(W+\{B^e\})\ne\varnothing\quad\Longleftrightarrow\quad e\in K.
\end{equation}
Flattening the expressions gives nodes for constants, sums, unions, intersections and copies. Ignoring dependencies of sums on their operands leaves an acyclic graph, since each recursion passes through a positive sum. Thus membership can be evaluated by length, then in topological order within a length.

\subsection{Propagation to every node}
We need all the auxiliary sets to become periodic upon acceptance. The mechanism below is related to the cofiniteness construction in \cite{JO}. Use two colors $L,R$. Each label $i$ has a seed $E_i$ and two lists of alternatives. An alternative on side $s$ is $X_a+X_b+\{t\}$ with both input labels of color $s$ and $t\ge0$. The set $X_i$ is its seed united with the intersection of the two side unions. An empty list gives the empty set. We will ensure that no alternative uses its own target as an input.

Make four copies of each node, one per color and bit $p\in\{0,1\}$. To define an output of bit $p$, take inputs on side $s$ from copies of color $s$ and bit $1-p$. Provide protected labels $O_s=\{0\}$ and $U_s=\{1\}$ of color $s$, with seeds only. A single input on side $s$ means pairing it with $O_s$. The opposite bit excludes self-use even for recursive nodes. Offsets initially vanish. Implement a sum by its pair on both sides, a copy by its single input on both sides, and a union by both single inputs as alternatives on both sides. For an intersection take the first single input on the left and the second on the right. Constants use seeds only. All other computational seeds are empty. Before the following additions the four copies agree by the dependency order.

Provide four protected copies of $A=\Pos$, with seed $\{1\}$ and the pair of the opposite-bit copy of $A$ and $U_s$ on each side $s$. Use bit zero wherever a bit is unspecified below. Introduce new labels $T$ of color $L$ and $H$ of color $R$, with empty seeds, by
\[
 T=(W_L+U_L+\{x\})\cap(V_R+U_R),\qquad
 H=(T+A_L)\cap(A_R+A_R),\qquad x=B^e .
\]
Here $W_L,V_R$ are computational copies. To every computational copy, including the constants, add $T+A_L$ on the left and $H+A_R$ on the right. Do not change the protected labels, $T$ or $H$. Only the indicated offset $x$ varies.

These equations have a unique solution with all labels except the two zero labels supported on positive lengths. Dependencies using $O_s$ keep the original acyclic order at a given length. All other pairs use shorter lengths. If $e\notin K$, the old computation with $T=H=\varnothing$ is a solution by \eqref{decision}, hence the only one. In particular a copy of $\Pow(1)$ retains its unbounded gaps. If $e\in K$, the original memberships persist by monotonicity and induction. A common element of the intersection in \eqref{decision}, increased by one, therefore gives some $n\in T$. Then $H$ contains every integer above $n$. Above $n+1$ both added alternatives hold at every computational copy. Thus every such copy is cofinite, and so too is $T$ by its defining equation. Every protected label is a singleton or cofinite.

\subsection{One set and one intersection}
\begin{proof}[Completion of the proof of Lemma~\ref{hard}]
Number the $m$ labels from $0$ to $m-1$, starting with the two zero labels, so the ordinary input of a pair using a zero label precedes its target. Following the residue method of \cite{JO,OR,EG,Long}, put
\[
 d=6^m,\quad z_i=\begin{cases}6^i&i<2,\\ 6^i-d&i\ge2,\end{cases}
 \qquad Z_*=\bigcup_i\{dn+z_i:n\in X_i\}.
\]
Every encoded integer is positive since only the first two labels can contain zero. The same encoding of the seeds gives $E$, which contains $1$. A rule with target $i$, operand multiset $A=[a,b]$ and offset $t$ contributes $z_i-z_A+dt$, where $z_A=z_a+z_b$, to $I$ or $J$ according to side. A pair with a zero label and an ordinary input gives a positive difference $6^i-6^a-6^b$ by the numbering. For two ordinary inputs the shift is at least $d-2\cdot6^{m-1}+1$. Fixed shifts are at most $7d/6$. The variable left shift is $\sigma+dx$ with $\sigma\ge 2d/3$, so it is distinct from all fixed shifts.

Suppose a left sum using an actual pair $C$ and rule $(i,A,t)$ coincides with a right sum using an actual pair $D$ and rule $(j,A',t')$. Modulo $d$ this implies
\[
                     z_C+z_i+z_{A'}\equiv z_D+z_j+z_A\pmod d.
\]
Replacing representatives by powers of six gives five terms on each side. There is no carry and neither sum reaches $d$. Hence as multisets
\[
                            C+[i]+A'=D+[j]+A.
\]
If $i\ne j$, the triples $[i]+A'$ and $[j]+A$ have disjoint supports by opposite colors and exclusion of self-use. Two entries of $D$ cannot supply three. Therefore $i=j$. After cancellation, $C$ must cover $A$ including multiplicity, so $C=A$ and $D=A'$. The common integer is exactly $d(n_a+n_b+t)+z_i$ on the left, with the corresponding right expression at the same length. Conversely any two intended witnesses produce such an equality. Adding the seeds shows that $Z_*$ solves \eqref{set}, hence equals $Z$.

The decoding identity for $i\ge2$ is $n\in X_i$ if and only if $dn+z_i\in Z$ for $n\ge1$, since the residues are distinct. On acceptance the singleton and cofinite labels give a periodic tail modulo $d$. Otherwise restriction to the progression of a copy of $\Pow(1)$ recovers $\{B^j:j\ge0\}$. This infinite set has unbounded gaps, whereas restriction of an eventually periodic set to a progression is eventually periodic in its index. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Use Lemma~\ref{hard} in the rule table. Row 6 adds just one rule with $\alpha=320\sigma+8$ and $\beta=320d$. Proposition~\ref{link} gives all the conclusions, including hardness. For a fixed $e$ the system is computable, so Section~1 gives the upper bound also on this index set.
\end{proof}

\begin{corollary}
No computable function of the varying left-hand length bounds the size of a smallest deterministic outcome automaton on the regular instances of this family.
\end{corollary}
\begin{proof}
Such a bound would allow the test of Section~\ref{sec:upper} to terminate also in the negative case, by examining all automata up to the proposed number of states.
\end{proof}

\section{Finite checks and reproducibility}
For a small example take $E=\{0\}$, $I=\{2\}$, $J=\{1,2\}$. Substitution in \eqref{set} gives $Z=\Lft=2\N$ and $\Rgt=\N$. At the first three $X_t$ the values are $17,16,17$. In particular a right hit alone leaves $16$ missing. At $X_2=706$, row 7 can use $C_0=118$ and $D_0=165$ with $k=423$, giving $16\oplus16\oplus2=2$. Row 2 reaches $F_2=704$ of value $16$, so the mex is $17$.

The proof does not require a computer search. The ancillary Python programs use the standard library (Python 3.9 or later). From the source directory run
\begin{verbatim}
python3 anc/verify.py
python3 anc/check_machine.py
python3 anc/compile_rules.py anc/example.json 1 --output rules.txt
\end{verbatim}
The first program checks the local residue conditions, computes mexes for every binary word through length $16$ by literal substring replacement, and tests additional contexts by one-step replacement using predicted child values. It also evaluates all boundary types through length $3200$ on seven instances. The second compares bounded equation solutions with direct execution for $53$ programs and tests the rule encoding. The last command constructs the finite rule list for an illustrative one-register program accepting just zero, here on input one. Each word is represented by the lengths of its consecutive $a$-runs in hexadecimal, including zero lengths, with an implicit $b$ between each pair of entries. The fixed system has $4434$ rules in this example. The varying left-hand length has $2657$ binary digits. Compilation does not simulate the machine to acceptance.

\section{Provenance}
Christopher D. Long directed the investigation. OpenAI Codex developed the binary construction and proofs, drafted the manuscript, searched the literature, and wrote and ran the checks. The computation encoding and parts of the compiler adapt \cite{Long}. The two-test construction draws on Eggimann and Grigoruk \cite{EG}, licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Here fixed runs inserted by substring rules replace the octal realization, and we account for arbitrary word boundaries.

\end{document}